\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={A separable II1 factor elementarily distinct from its opposite},pdfauthor={Zhenyu Sun}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\U}{\mathcal U}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\op}{\mathrm{op}}
\newcommand{\II}{\mathrm{II}_1}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\bt}{\mathbin{\overline\otimes}}
\newcommand{\El}{\mathbb E}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\abs}[1]{\left|#1\right|}

\title{A separable $\mathrm{II}_1$ factor elementarily distinct\\ from its opposite}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a separable McDuff~$\II$ factor~$M$ and a parameter-free continuous sentence that vanishes on~$M$ and has value at least~$\sqrt3/238$ on its opposite. Thus no tracial ultrapower of~$M$ is isomorphic to any tracial ultrapower of~$M^{\op}$.

The sentence tests how one approximate implementer conjugates another. For a family of crossed products we compute its zero set as the scalar parameter varies and obtain uniform bounds in terms of distance to this set. The zero set determines both the elementary theory and the isomorphism class through an integer and a square class.
\end{abstract}

{\small\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

For a tracial von Neumann algebra~$N$, the opposite algebra~$N^{\op}$ has the same underlying complex vector space, trace and involution, with the order of multiplication reversed. Connes constructed a separable~$\II$ factor not isomorphic to its opposite~\cite{Con}. Peterson's Problem U.3~\cite{Pet} asks whether this distinction can persist in every tracial ultrapower. We give an affirmative answer.

\begin{theorem}\label{thm:peterson}
There exist a separable McDuff~$\II$ factor~$M$ and a parameter-free continuous sentence~$\Phi$ in the language of tracial von Neumann algebras such that
\begin{equation*}
 \Phi(M)=0\,,\qquad \Phi(M^{\op})\ge\frac{\sqrt3}{238}\,.
\end{equation*}
In particular,~$M\not\equiv M^{\op}$ and~$M^{\mathcal U}\not\cong(M^{\op})^{\mathcal V}$ for any two ultrafilters~$\mathcal U,\mathcal V$.
\end{theorem}

Here~$\equiv$ denotes equality of all continuous sentence values. A factor is McDuff if it absorbs the hyperfinite~$\II$ factor tensorially. Separable means having separable predual. Goldbring and Sinclair~\cite[Proposition~1.1]{GS} showed that the tracial von Neumann algebras elementarily equivalent to their opposites form an elementary class. Theorem~\ref{thm:peterson} gives a factor outside that class. Boutonnet, Chifan and Ioana~\cite{BCI} distinguished the ultrapowers of a continuum of separable factors. In the present problem the two factors to be distinguished are related by reversal of every product, which suggests looking for an invariant that changes by complex conjugation.

\subsection{The scalar obstruction}

Suppose~$\alpha$ is an automorphism of a factor and~$\alpha^p=\Ad a$ for a unitary~$a$. Since~$\alpha$ commutes with~$\alpha^p$, the unitaries~$\alpha(a)$ and~$a$ implement the same automorphism. Hence~$\alpha(a)=\xi a$ with~$\xi^p=1$. The same computation for~$\alpha^k$ uses~$a^k$ and gives
\begin{equation*}
 (\alpha^k)^p=\Ad a^k\,,\qquad \alpha^k(a^k)=\xi^{k^2}a^k\,.
\end{equation*}
One factor of~$k$ comes from the automorphism and the other from its implementer. In the opposite algebra the implementer for~$\alpha^p$ is~$a^*$, so the scalar becomes~$\bar\xi$.

Such obstructions occur in Connes's work on periodic automorphisms~\cite{Per}. Jones~\cite{Jon} studied a related scalar obtained by evaluating an approximately inner automorphism on a sequence of implementing unitaries. In Viola's subfactor construction~\cite{Vi}, two kernels with conjugate obstructions yield a factor for which a generator of Connes's~$\chi$-group has Jones invariant~$e^{2\pi i/9}$. In our examples the same ninth root appears as the parameter of a finite sentence. We extract the scalar by quantifying only over elements of the tracial algebra. In particular, the subfactors used in the proof need neither be definable nor be preserved by isomorphisms.

\subsection{The family and its classification}

Section~\ref{sec:sentence} defines sentences~$\Phi_{L,\lambda}$ indexed by an integer~$L\ge3$ and a phase~$\lambda\in\T$. The choice~$L=3$ suffices throughout. Section~\ref{sec:construction} constructs a factor~$M_{p,c}$ for every integer~$p\ge2$ and unit~$c$ modulo~$p$. Define
\begin{equation}\label{eq:Z}
 \eta=\exp(2\pi i/p^2)\,,\qquad
 Z_{p,c}=\{\eta^{k(ck+pb)}:0\le k,b<p\}\,.
\end{equation}
The indices~$k,b$ are integers. Changing the representative of~$c$ only permutes the choices of~$b$ for each~$k$.

\begin{theorem}\label{thm:main}
The factors~$M_{p,c}$ are separable McDuff~$\II$ factors. For every~$L\ge3$ and~$\lambda\in\T$,
\begin{equation}\label{eq:zeros}
 \frac{\dist(\lambda,Z_{p,c})}{65\pi}
 \le\Phi_{L,\lambda}(M_{p,c})
 \le\frac{\dist(\lambda,Z_{p,c})}{2}\,,
\end{equation}
where distance is measured in~$\C$. For any two members of the family,
\begin{equation*}
 \begin{aligned}
 M_{p,c}\equiv M_{q,c'}\quad
 &\Longleftrightarrow\quad M_{p,c}\cong M_{q,c'}\\
 &\Longleftrightarrow\quad p=q\ \text{ and }\ c\equiv c'a^2\pmod p
 \ \text{ for some }a\in(\Z/p\Z)^\times\,.
 \end{aligned}
\end{equation*}
Moreover~$M_{p,c}^{\op}\cong M_{p,-c}$. All members of the family have the same universal theory and the same existential theory.
\end{theorem}

It follows that~$M_{p,c}\equiv M_{p,c}^{\op}$ precisely when~$-1$ is a square modulo~$p$. If this fails, no ultrapower of the factor is isomorphic to any ultrapower of its opposite. For an odd prime~$p$ and~$c=1$, putting~$\zeta=\eta^p$ gives the particularly simple zero set
\begin{equation*}
 Z_{p,1}=\{1\}\cup
 \{\lambda\in\T:\lambda^p=\zeta^{k^2}\text{ for some }1\le k<p\}\,.
\end{equation*}
In this case the two theories differ exactly when~$p\equiv3\pmod4$. Theorem~\ref{thm:peterson} uses~$M=M_{3,1}$ and~$\Phi=\Phi_{3,\eta}$ with~$\eta=e^{2\pi i/9}$.

\subsection{How the sentence detects the obstruction}

In~$M_{p,c}$ we construct increasing subfactors~$D_n$ with weakly dense union and write~$E_n=D_n'\cap M_{p,c}$. On~$D_n$ a unitary~$u$ implements the desired action exactly. A later implementer~$W$ agrees with that action on~$D_n$ and conjugates~$u$ to~$\lambda u$. This accounts for the phases in~\eqref{eq:Z}.

To exclude all other phases, one must recognize what arbitrary approximate solutions to the same relations can do. Section~\ref{sec:test} gives eight unitaries in~$D_n$ on which approximate agreement of~$\Ad u$ and~$\Ad W$ forces~$W^*u$ close to~$E_n$. For each~$z\in\U(E_n)$, the sentence allows a different~$W$ that nearly fixes~$z$, while~$u$ stays fixed. Thus~$u^*zu$ is close to~$E_n$ uniformly in~$z$. Section~\ref{sec:normalization} turns this one-sided estimate into proximity to an exact normalizer. A suitable power of this normalizer splits as~$d'e'$ with~$d'\in D_n$ and~$e'\in E_n$. Choosing~$z=e'$ forces the scalar on~$d'$ to agree approximately with the corresponding power of~$\lambda$. Section~\ref{sec:compute} quantifies this comparison, and Section~\ref{sec:classification} recovers the isomorphism class from the resulting zero set.

\section{A sentence for the phase}\label{sec:sentence}

Throughout, we equip each von Neumann algebra under consideration with a faithful normal tracial state~$\tau$. Write~$\norm{x}^2=\tau(x^*x)$, let~$\U(N)$ denote the unitary group of~$N$, and put~$\Ad u(x)=uxu^*$. For a von Neumann subalgebra~$A\subset N$, the trace-preserving conditional expectation~$\El_A$ acts on~$L^2(N)$ as the orthogonal projection onto~$L^2(A)$. Thus~$\dist_2(x,A)=\norm{x-\El_A x}$.

Suppose an automorphism~$\theta$ of a factor can be approximated on finite sets by inner automorphisms~$\Ad u_n$. If~$\theta(u_n)=\lambda u_n$, a later implementer~$W$ should agree with~$u_n$ on the original finite set and conjugate~$u_n$ almost to~$\lambda u_n$. We also want to control the action of~$W$ on an element~$z$ chosen \emph{after}~$u_n$. In our examples~$\theta$ fixes a subalgebra pointwise, and three commutators measure how far~$z$ lies from it.

For an integer~$L\ge3$ and~$\lambda\in\T=\{z\in\C:|z|=1\}$, define
\begin{equation}\label{eq:phi}
 \Phi_{L,\lambda}(N)=\frac12\inf_{\mathbf a}\sup_{\mathbf t}\inf_u\sup_z\inf_W
        L_\lambda(\mathbf a,\mathbf t,u,z,W)\,,
\end{equation}
where all variables are unitaries, the tuples~$\mathbf a$ and~$\mathbf t$ have lengths~$L$ and~$L+5$, and
\begin{equation*}
 L_\lambda=\max\left\{
 \begin{aligned}
 &\max_i\norm{Wt_iW^*-ut_iu^*},\\
 &\norm{WuW^*-\lambda u},\\
 &\big(\norm{WzW^*-z}-3\max_j\norm{[z,a_j]}\big)_+
 \end{aligned}\right\}\,.
\end{equation*}
Here~$s_+=\max\{s,0\}$. The estimate
\begin{equation}\label{eq:lip}
 \abs{\Phi_{L,\lambda}(N)-\Phi_{L,\mu}(N)}\le\tfrac12|\lambda-\mu|
\end{equation}
follows from the second term and is uniform in~$N$.

We explain why~\eqref{eq:phi} is a parameter-free continuous sentence with values in~$[0,1]$. For any~$x$ in a finite tracial von Neumann algebra~$N$ the polar part extends to a unitary~$v$. Indeed, take a maximal partial isometry extending the polar part, with initial and final complements~$e,f$. Then~$fNe=0$, since the polar part of a nonzero element of~$fNe$ would extend it further. The projection~$z=\bigvee_{u\in\U(N)}ueu^*$ is central and orthogonal to~$f$. Traciality gives~$\tau(e)=\tau(ze)=\tau(zf)=0$, and~$\tau(f)=\tau(e)$, proving unitarity.

For every such~$x$ we have~$\norm{x-v}=\norm{1-|x|}\le\norm{1-x^*x}$, since~$|1-t|\le|1-t^2|$ for~$t\ge0$. Thus in an infimum of an expression that is~$K$-Lipschitz on the contraction ball, we can replace a unitary variable by a contraction and add the penalty~$K\norm{1-x^*x}$. For suprema we subtract the penalty. The expressions here are Lipschitz on contractions by telescoping products. Clipping to the original range, we can eliminate the unitary quantifiers from the inside out, one coordinate at a time. For the phase test put~$A=WuW^*$ and use
\begin{equation*}
 \norm{A-\lambda u}^2
 =\norm{A}^2+\norm{u}^2-2\operatorname{Re}\big(\bar\lambda\,\tau(Au^*)\big)\,.
\end{equation*}
Taking~$t\mapsto\sqrt{t_+}$ of the right side uses a continuous connective defined even when the inputs do not arise from operators. We allow arbitrary continuous connectives. In the countable syntax with the usual dyadic connectives, each~$\Phi_{L,\lambda}$ is a uniform limit of parameter-free sentences, by uniform approximation on compact intervals and nonexpansiveness of the quantifiers. Thus the theory still determines each value and hence the whole zero set. For Theorem~\ref{thm:peterson} one approximation suffices. If~$\Psi$ approximates~$\Phi$ uniformly within a dyadic~$\epsilon<(\sqrt3/238)/4$, then~$\min\{1,2(\Psi-\epsilon)_+\}$ still vanishes on~$M$ and has value at least~$\sqrt3/238$ on~$M^{\op}$.

In the opposite algebra the trace and involution are unchanged and products are reversed. Replacing~$u,W$ by~$u^*,W^*$ in the reversed expression restores the first and third tests. The second becomes the norm of the adjoint of~$WuW^*-\bar\lambda u$. Thus
\begin{equation}\label{eq:op}
 \Phi_{L,\lambda}(N^{\op})=\Phi_{L,\bar\lambda}(N)\,.
\end{equation}

\section{The factors and their relative commutants}\label{sec:construction}

Fix an integer~$p\ge2$ and an integer~$c$ coprime to~$p$. We use the notation
\begin{equation*}
 m=p^2\,,\qquad \eta=\exp(2\pi i/m)\,,\qquad \zeta=\eta^p\,.
\end{equation*}
The first crossed product supplies an automorphism whose~$p$th power is inner. The second places this automorphism next to free generators. Commutation with just three of them will locate the first crossed product inside the second.

\subsection{The two crossed products}

In~$M_m(\C)$ take the clock~$d$ and shift~$s$ given by~$d e_j=\eta^j e_j$ and~$s e_j=e_{j+1}$, with indices modulo~$m$. Thus~$ds=\eta sd$. With the product trace form
\begin{equation*}
 T=\overline{\bigotimes}_{i\ge1}M_m(\C)\,,\qquad
 \rho=\bigotimes_{i\ge1}\Ad d\,,\qquad
 R=T\rtimes_{\rho^p}\Z/p\Z\,.
\end{equation*}
We use the tracial von Neumann tensor product throughout. Write~$d_i,s_i$ for the copies in leg~$i$ and~$r$ for the canonical implementing unitary, so~$r^p=1$. The factor~$T$ is hyperfinite. If~$0<j<p$, then~$\rho^{pj}(s_i)=\zeta^j s_i$, whereas every inner automorphism of~$T$ moves~$s_i$ by a quantity tending to zero in~$2$-norm, by approximation of its implementer in finitely many legs. Thus every nonidentity power of~$\rho^p$ is outer. It follows that~$T'\cap R=\C$ and~$R$ is a factor. Indeed, any nonzero Fourier coefficient of a commuting element at degree~$j\ne0$ would intertwine~$\rho^{pj}$ with the identity. In a factor such an intertwiner is a scalar multiple of a unitary, since both of its absolute squares are central.

The prescriptions
\begin{equation}\label{eq:delta}
 \delta|_T=\rho\,,\qquad \delta(r)=\zeta^{-c}r
\end{equation}
preserve the covariance relation and the trace, with inverse obtained by using~$\rho^{-1}$ and~$\zeta^c$. They give an automorphism satisfying~$\delta^p=\Ad r$ and~$\delta^m=\id$.

Let~$\Gamma=\F_m\rtimes\Z/m\Z$, with cyclic generator~$w$ acting on the free generators~$g_j$ by~$wg_jw^*=g_{j+1}$, where~$j\in\Z/m\Z$. Eliminating all~$g_j$ except~$g_0$ gives the presentation~$\langle g_0,w\mid w^m=1\rangle$. Let~$\F_m$ act trivially on~$R$ and let~$w$ act by~$\delta$. Set
\begin{equation}\label{eq:example}
 M=M_{p,c}=R\rtimes\Gamma
   =\big(R\bt L(\F_m)\big)\rtimes\Z/m\Z\,.
\end{equation}
We identify group elements with the canonical unitaries. The algebra depends on~$c$ only through its residue modulo~$p$.

\begin{lemma}\label{lem:free}
For every~$x\in M$,
\begin{equation}\label{eq:free}
 \norm{x-\El_R x}\le \frac32\max_{0\le j\le2}\norm{[x,g_j]}\,.
\end{equation}
In particular,~$\{g_0,g_1,g_2\}'\cap M=R$, and~$M$ is a separable~$\II$ factor.
\end{lemma}
\begin{proof}
Let~$H=\langle g_0,g_1,g_2\rangle\cong\F_3$. Conjugation by~$H$ permutes the copies of~$L^2(R)$ indexed by~$\Gamma\setminus\{1\}$ in~$L^2(M)\ominus L^2(R)$, acting trivially on their coefficients. Each stabilizer is cyclic or trivial. To see this, use the free product~$\Gamma=\Z*(\Z/m\Z)$ acting on its Bass--Serre tree. A nonidentity element fixing a vertex fixes a unique one, since edge stabilizers are trivial, so its centralizer lies in a cyclic vertex group. Otherwise it translates an axis. Its centralizer acts by translations on the axis, faithfully by triviality of the edge stabilizers.

In each orbit the Schreier graph for~$H$ has degree six, with loops counted twice. Its fundamental group identifies with a stabilizer by reading the labels on based loops. A reduced loop in a subgraph remains reduced in the full graph. Thus each finite connected subgraph has fundamental group of rank at most one and has at most as many edges as vertices. Counting internal edges shows that every finite vertex set~$A$ has at least~$4|A|$ edges leaving it. For a nonnegative finitely supported function~$f$, integrate this inequality over the level sets of~$f^2$ and apply Cauchy--Schwarz to obtain
\begin{equation*}
 4\norm{f}^2
 \le\sum_{\{a,b\}}|f(a)^2-f(b)^2|
 \le\left(\sum_{\{a,b\}}|f(a)-f(b)|^2\right)^{1/2}\!\sqrt{12}\,\norm{f}\,.
\end{equation*}
Each positive generator edge occurs once, with multiplicities. Apply the estimate to the norms of the Fourier coefficients, using the reverse triangle inequality and density. This gives~$\sum_{j=0}^2\norm{[x,g_j]}^2\ge(4/3)\norm{x-\El_R x}^2$, proving~\eqref{eq:free}. A central element now belongs to~$R$ and is scalar. The crossed product has separable predual and contains the diffuse factor~$T$.
\end{proof}

\subsection{A cyclic decomposition at each stage}\label{subsec:stages}

For~$n\ge1$ write~$T_n$ for the first~$n$ tensor legs,~$S_n$ for the remaining legs, and~$d_{[n]}=d_1\cdots d_n$. Remove the inner actions on~$T_n$ by setting
\begin{equation*}
 r_n=d_{[n]}^{-p}r\,,\qquad w_n=d_{[n]}^{-1}w\,,\qquad
 R_n=W^*(S_n,r_n)\,.
\end{equation*}
Both~$r_n$ and~$w_n$ commute with~$T_n$. The relations and the crossed product trace give~$R=T_n\bt R_n$, where~$R_n$ is the same crossed product on the tail. The restriction~$\delta_n=\Ad w_n|_{R_n}$ is the tail version of~\eqref{eq:delta}. Put
\begin{equation*}
 D_n=W^*(T_n,r,w,g_0)\,,\qquad E_n=R_n^{\delta_n}\,,\qquad C_n=D_n\vee E_n\,.
\end{equation*}
The~$D_n$ increase with weakly dense union in~$M$. We will see that~$E_n$ is the relative commutant of~$D_n$ and that adjoining a single normalizing unitary to~$C_n$ recovers~$M$.

\begin{proposition}\label{prop:stage}
The algebras~$D_n$ and~$E_n$ are~$\II$ factors,~$D_n'\cap M=E_n$, and~$C_n=D_n\bt E_n$ in the product trace. Put~$s'=s_{n+1}$ and
\begin{equation*}
 v_n=(s')^{-c}w_n\,,\qquad a_n=w_n^p r_n\,,\qquad
 b_n=\eta^{-cp(p-1)/2}(s')^{-cp}r_n^{-1}\,.
\end{equation*}
Then~$a_n\in\U(D_n)$,~$b_n\in\U(E_n)$, and~$v_n$ normalizes both factors, with
\begin{equation}\label{eq:anomaly}
 v_n^p=a_n b_n\,,\qquad \Ad v_n(a_n)=\zeta^c a_n\,,\qquad
 \Ad v_n(b_n)=\zeta^{-c}b_n\,.
\end{equation}
For~$0<j<p$, the restriction of~$\Ad v_n^j$ to either factor is outer, and
\begin{equation}\label{eq:fourier}
 L^2(M)=\bigoplus_{j=0}^{p-1}L^2(C_n)v_n^j\,.
\end{equation}
\end{proposition}
\begin{proof}
Commuting with the~$g_j$ and~$T_n$ puts an element in~$R_n$ by Lemma~\ref{lem:free}. Commuting there with~$w$ means being fixed by~$\delta_n$. This already implies commutation with~$r_n$, since~$\delta_n^p=\Ad r_n$. Conversely such fixed points commute with every generator of~$D_n$.

The coefficient algebra~$W^*(T_n,r)=T_n\bt W^*(r_n)$ is~$\Gamma$-invariant, so taking the identity Fourier coefficient gives~$D_n\cap R=W^*(T_n,r)$. A central element of~$D_n$ must therefore lie in~$W^*(r_n)$ and be fixed by~$w$. This forces it to be scalar, as multiplication by~$\zeta^{-c}$ permutes the~$p$th roots of unity transitively.

Let~$q$ be the spectral projection of~$r_n$ at~$1$. Then~$\tau(q)=1/p$, and every element of~$E_n$ commutes with~$q$. Compression to~$q$ identifies~$E_n$ with~$qR_n q$, with inverse~$x\mapsto\sum_{j=0}^{p-1}\delta_n^j(x)$. Indeed the projections~$\delta_n^j(q)$ partition~$1$, and~$\delta_n^p$ fixes the corner pointwise. Thus~$E_n$ is a~$\II$ factor, as is~$D_n$ since it contains~$L(\F_m)$. For~$y\in E_n$, the element~$\El_{D_n}(y)$ is central in~$D_n$, hence equals~$\tau(y)1$. The product trace identifies the commuting pair with its spatial tensor product by the trace representation.

The three relations
\begin{equation*}
 w_ns'w_n^*=\eta s'\,,\qquad w_nr_nw_n^*=\zeta^{-c}r_n\,,\qquad
 r_ns'r_n^*=\zeta s'
\end{equation*}
explain the choice of~$v_n$. The shift cancels the phase on~$r_n$. Conjugation by~$v_n$ fixes~$T_n$ pointwise, fixes~$r_n$, sends~$g_j$ to~$g_{j+1}$ and sends~$w_n$ to~$\eta^c w_n$. On~$E_n$ it acts by conjugation by~$(s')^{-c}$, which preserves~$E_n$ because~$s'$ is a~$\delta_n$-eigenunitary. Also~$(s')^{-cp}r_n^{-1}$ is fixed by~$\delta_n$. Moving the shifts to the left in~$v_n^p$ gives~$\eta^{-cp(p-1)/2}(s')^{-cp}w_n^p$. Since~$w_n^p$ commutes with both~$(s')^{-cp}$ and~$r_n$, this equals~$a_nb_n$. The action on~$a_n$ now gives the first phase in~\eqref{eq:anomaly}, and invariance of~$v_n^p$ gives the other.

Write~$\alpha=\Ad v_n|_{D_n}$ and~$\beta=\Ad v_n|_{E_n}$. We have~$\alpha^p=\Ad a_n$. If~$\alpha^j$ were inner for~$0<j<p$, then so would be~$\alpha^g$ for~$g=\gcd(j,p)$ by B\'ezout's identity. Writing~$\alpha^g=\Ad y$ would make~$y^{p/g}$ a scalar multiple of~$a_n$, forcing~$\alpha^g(a_n)=a_n$. This contradicts~$\zeta^{cg}\ne1$. The argument for~$\beta$ uses~$b_n$ and~$\zeta^{-c}$.

For~$0<j<p$, any nonzero slice over~$D_n$ of~$\El_{C_n}(v_n^j)$ would intertwine the identity on~$E_n$ and~$\beta^j$. Hence~$\El_{C_n}(v_n^j)=0$, proving orthogonality in~\eqref{eq:fourier}. Finally,~$v_n$ and~$w_n$ recover~$s'$ since~$c$ is coprime to~$m$. Every~$\delta_n$-eigenvector of eigenvalue~$\eta^j$ becomes fixed upon right multiplication by~$(s')^{-j}$. Finite cyclic Fourier decomposition thus gives~$R_n=W^*(E_n,s')$. It follows that~$M=W^*(C_n,v_n)$, and~$v_n^p\in C_n$ gives the asserted span.
\end{proof}

\subsection{The phase of a power}\label{subsec:power}

Multiplying~$v_n^k$ by unitaries in the two factors changes the implementers of its inner powers. The scalar by which it acts on the first implementer survives this change.

\begin{lemma}\label{lem:power}
Let~$u_0=d_0e_0v_n^k$, where~$d_0\in\U(D_n)$,~$e_0\in\U(E_n)$ and~$0\le k<p$. For any integer~$t\ge1$ with~$p\mid kt$, put~$h=kt/p$. There are~$d'\in\U(D_n)$ and~$e'\in\U(E_n)$ such that
\begin{equation}\label{eq:power}
 u_0^t=d'e'\,,\qquad \Ad u_0(d')=\zeta^{ckh}d'\,.
\end{equation}
\end{lemma}
\begin{proof}
Using~$\alpha,\beta$ from the preceding proof, take products in increasing order of~$i$ and put
\begin{equation*}
 d'=\Big(\prod_{i=0}^{t-1}\alpha^{ki}(d_0)\Big)a_n^h\,,\qquad
 e'=\Big(\prod_{i=0}^{t-1}\beta^{ki}(e_0)\Big)b_n^h\,.
\end{equation*}
Expansion of~$u_0^t$ gives the first identity. In~$d_0\alpha^k(d')d_0^*$ the last shifted factor is~$\alpha^{kt}(d_0)=a_n^h d_0 a_n^{-h}$. Thus~$\alpha^{kt}(d_0)a_n^hd_0^*=a_n^h$, leaving precisely the scalar from~$\alpha^k(a_n^h)=\zeta^{ckh}a_n^h$.
\end{proof}

\section{Eight unitaries detecting the relative commutant}\label{sec:test}

We need a bound on the distance to~$E_n$ that is uniform both in the stage~$n$ and in the period~$p$. Three unitaries detect~$R$ by~\eqref{eq:free}. Four more remove the first~$n$ tensor legs. For the last step a small commutator with~$w$ alone would give poor control as~$m$ grows. We replace~$w$ by a unitary whose conjugation, followed by expectation onto~$R$, averages all powers of~$\delta$.

\subsection{A matrix estimate}

The proof below adapts the shear argument for relative property~(T) in~\cite[Theorem~2.1 and Lemma~2.2]{Sha}. Working with the squared norms of matrix coefficients gives a direct estimate in all dimensions.

\begin{lemma}\label{lem:matrix}
For every~$q\ge2$ there exist four unitaries~$h_1,\ldots,h_4\in M_q(\C)$ such that for every finite tracial von Neumann algebra~$B$ and every~$x\in M_q(\C)\bt B$,
\begin{equation*}
 \norm{x-\El_{1\otimes B}x}\le \frac92\max_{1\le i\le4}\norm{[x,h_i\otimes1]}\,.
\end{equation*}
\end{lemma}
\begin{proof}
Let~$X,Z$ be the shift and clock in dimension~$q$, so~$ZX=\omega XZ$ with~$\omega=e^{2\pi i/q}$. The monomials~$X^a Z^b$ form an orthonormal basis for the normalized trace. Take~$h_1=X$,~$h_2=Z$. For~$h_3,h_4$ take inner implementers of the two substitutions
\begin{equation*}
 (X,Z)\longmapsto(X,\gamma XZ)\,,\qquad
 (X,Z)\longmapsto(\gamma XZ,Z)\,,\qquad \gamma^q=(-1)^{q-1}\,.
\end{equation*}
Each pair satisfies the same commutation and order relations since~$(XZ)^q=(-1)^{q-1}1$. These relations present~$M_q(\C)$, as they reduce every word to the span of the~$q^2$ basis monomials. Each substitution generates the full matrix algebra and hence defines an automorphism. On basis indices the two substitutions act, up to phases on the vectors, by
\begin{equation*}
 U(a,b)=(a+b,b)\,,\qquad V(a,b)=(a,b+a)\,.
\end{equation*}

Subtract the scalar matrix component of~$x$ and, unless the difference vanishes, normalize it to have~$2$-norm one. Let~$H$ be the largest of the four displacements of this vector under conjugation. The squared~$L^2(B)$-norms of its coefficients define a probability measure~$\mu$ on the nonzero index pairs. Use representatives in~$[-q/2,q/2)$ and let~$K$ consist of the pairs with~$\max(|a|,|b|)<q/4$. Conjugation by~$X$ and~$Z$ multiplies the coefficients by~$\omega^{-b}$ and~$\omega^a$, respectively. Off~$K$ at least one multiplier differs from~$1$ by at least~$\sqrt2$, so~$2\mu(K^c)\le2H^2$.

For~$S=U,V,U^{-1},V^{-1}$ and every set~$A$ one has
\begin{equation}\label{eq:mass}
 |\mu(SA)-\mu(A)|\le H\,.
\end{equation}
Indeed, the coefficient norms before and after conjugation are unit vectors in~$\ell^2$ at distance at most~$H$. The sum of the absolute differences of their squares is at most~$2H$ by Cauchy--Schwarz, and the signed differences sum to zero.

Partition the nonzero pairs into~$P=\{ab>0\ \text{or}\ b=0\}$ and~$Q=\{ab<0\ \text{or}\ a=0\}$. There is no reduction modulo~$q$ in any of the four shear images of~$K$. The images~$U(P\cap K)$ and~$V(P\cap K)$ lie in~$P$ and are disjoint, since the first has~$|a|>|b|$ and the second~$|a|\le|b|$. Likewise~$U^{-1}(Q\cap K)$ and~$V^{-1}(Q\cap K)$ lie in~$Q$, the first with~$|a|\ge|b|$ and the second with~$|a|<|b|$. Applying~\eqref{eq:mass} to these four images gives
\begin{equation*}
 1\ge2\mu(K)-4H\ge2-2H^2-4H\,.
\end{equation*}
Thus~$H\ge\sqrt{3/2}-1>2/9$. Undoing the normalization proves the lemma.
\end{proof}

\subsection{Averaging the cyclic action}

\begin{proposition}\label{prop:test}
There is a tuple~$\mathbf t_n$ of eight unitaries in~$D_n$ such that, for all~$x\in M$,
\begin{equation}\label{eq:test}
 \norm{x-\El_{E_n}x}\le\frac{11}{2}\max_i\norm{[x,t_{n,i}]}\,.
\end{equation}
\end{proposition}
\begin{proof}
Take~$g_0,g_1,g_2$, the four unitaries from Lemma~\ref{lem:matrix} in~$T_n=M_{m^n}(\C)$, and
\begin{equation*}
 F=\frac1{\sqrt m}\sum_{j=0}^{m-1}\chi_j w^j\,,\qquad
 \chi_j=\exp\big(\pi i j(j+m)/m\big)\,.
\end{equation*}
The scalars~$\chi_j$ are~$m$-periodic and~$\chi_{j+k}\overline{\chi_j}=\chi_k\eta^{jk}$. Thus the coefficient of~$w^k$ in~$FF^*$ is~$\chi_k m^{-1}\sum_{j=0}^{m-1}\eta^{jk}$, which proves unitarity. For~$y\in R$ only the diagonal terms of~$FyF^*$ survive expectation onto~$R$, giving
\begin{equation}\label{eq:flat}
 \El_R(FyF^*)=\frac1m\sum_{j=0}^{m-1}\delta^j(y)=\El_{R^\delta}y\,.
\end{equation}

Write~$H=\max_i\norm{[x,t_{n,i}]}$,~$y=\El_R x$ and~$y_n=\El_{R_n}y$. Lemma~\ref{lem:free} gives~$\norm{x-y}\le3H/2$. Since~$\El_R$ is~$T_n$-bimodular, Lemma~\ref{lem:matrix} gives~$\norm{y-y_n}\le9H/2$. By~\eqref{eq:flat},
\begin{align*}
 \norm{y-\El_{R^\delta}y}
 &\le\norm{\El_R(x-FxF^*)}+\norm{\El_R(F(x-y)F^*)}\\
 &\le H+\norm{x-y}\le5H/2\,.
\end{align*}
The expectation from~$R$ onto~$R_n$ commutes with~$\delta$, since~$\delta$ preserves~$R_n$. Applying this expectation to the last difference gives~$\norm{y_n-\El_{E_n}x}\le5H/2$. The three errors are orthogonal for the nested subalgebras~$R\supset R_n\supset E_n$. Consequently
\begin{equation*}
 \norm{x-\El_{E_n}x}^2\le \frac{3^2+9^2+5^2}{4}H^2\le\frac{11^2}{4}H^2\,.\qedhere
\end{equation*}
\end{proof}

\section{One-sided approximate normalization}\label{sec:normalization}

The sentence will give a unitary~$h$ for which every unitary in~$hEh^*$ is close to~$E$, with no initial control in the reverse direction. In the decomposition below, averaging over~$\U(E)$ shows that a single simple tensor in a single Fourier summand accounts for most of the~$L^2$-mass of~$h$.

\begin{lemma}\label{lem:uniform}
Let~$D,E$ be commuting subfactors of a finite factor~$N$, with~$C=D\vee E=D\bt E$ in the product trace. Suppose that a unitary~$v$ normalizes both factors,~$v^p\in C$, and
\begin{equation*}
 L^2(N)=\bigoplus_{k=0}^{p-1}L^2(C)v^k\,.
\end{equation*}
Assume~$\beta=\Ad v|_E$ has outer powers~$\beta^j$ for~$0<j<p$. For~$h\in\U(N)$ put~$\Delta=\sup_{x\in\U(E)}\dist_2(hxh^*,E)$. There are~$d\in\U(D)$,~$e\in\U(E)$ and~$0\le k<p$ with
\begin{equation}\label{eq:uniform}
 \norm{h-de v^k}\le\sqrt2\,\Delta\,.
\end{equation}
If~$\Delta<1$, the same choice also satisfies
\begin{equation}\label{eq:small}
 \norm{h-de v^k}\le\frac{\Delta}{\sqrt{1-\Delta^2}}\,.
\end{equation}
\end{lemma}
\begin{proof}
Take the Hilbert space Schmidt decomposition of each coefficient~$\El_C(hv^{-k})$ in~$L^2(D)\otimes L^2(E)$. List the terms across the finitely many degrees in decreasing order of their positive Schmidt coefficients, writing
\begin{equation*}
 h=\sum_i s_i(b_i\otimes c_i)v^{k_i}\,,\qquad
 s_1\ge s_2\ge\cdots>0\,,\qquad \sum_i s_i^2=1\,.
\end{equation*}
If the list is finite, partial sums beyond its last term mean the full sum. Within each degree, the~$b_i$ are orthonormal in~$L^2(D)$ and the~$c_i$ in~$L^2(E)$. We check that the individual vectors are bounded. Since~$L^2\subset L^1$ for a finite trace, they define normal functionals. For instance slicing~$\El_C(hv^{-k_i})$ with the normal functional~$b\mapsto\tau_D(b_i^*b)$ gives~$s_i c_i$, where~$\tau_D$ is the restricted trace. This slice agrees with the Hilbert space coefficient by pairing against elements of~$E$. The functional has norm~$\tau_D(|b_i|)$. Since~$\El_C(hv^{-k_i})$ is a contraction, we obtain
\begin{equation}\label{eq:slice}
 \|s_i c_i\|_\infty\le \tau_D(|b_i|)\,.
\end{equation}
Slicing in the other variable gives boundedness of~$b_i$.

For~$x\in\U(E)$ put~$F(x)=\El_E(hxh^*)$. If~$h_l$ is the sum of the first~$l$ terms, Fourier orthogonality followed by the trace on~$D$ gives
\begin{equation*}
 F_l(x)=\El_E(h_l x h_l^*)=\sum_{i\le l}s_i^2 c_i\beta^{k_i}(x)c_i^*\,.
\end{equation*}
These expressions converge in~$L^1$ to~$F(x)$ by the~$L^2$ convergence of~$h_l$ and H\"older's inequality. In particular~$P_l=F_l(1)$ increases to~$1$ in~$L^1$, so~$P_l\le1$. Complete positivity gives~$\|F_l(x)\|_\infty\le1$, for example by applying~$F_l$ entrywise to the positive matrix with diagonal entries~$1$ and off-diagonal entries~$x,x^*$. Thus~$\norm{F_l(x)-F(x)}^2\le2\|F_l(x)-F(x)\|_1\to0$.

To average all cross terms at once, form the vector
\begin{equation*}
 A=(s_i s_j c_i^*c_j)_{i,j}\in\bigoplus_{i,j}L^2(E)\,.
\end{equation*}
Indeed, the squared norm of its first~$l$ by~$l$ block is~$\tau_E(P_l^2)$, which tends to~$1$. On this direct sum let~$\U(E)$ act by the unitary representation
\begin{equation*}
 (\pi(x)Y)_{ij}=\beta^{k_i}(x)Y_{ij}\beta^{k_j}(x)^*\,.
\end{equation*}
In the expansion of~$\norm{F_l(x)}^2$, the term indexed by~$i,j$ is
\begin{equation*}
 s_i^2s_j^2\tau_E\big(c_j^*c_i\,\beta^{k_i}(x)^* c_i^*c_j\,\beta^{k_j}(x)\big)
 =\langle(\pi(x^*)A)_{ij},A_{ij}\rangle\,,
\end{equation*}
where the inner product is linear in the first variable. Passing to the limit gives
\begin{equation}\label{eq:orbit}
 \norm{F(x)}^2=\langle\pi(x^*)A,A\rangle\,.
\end{equation}

An invariant entry~$Y_{ij}$ would intertwine~$\beta^{k_j}$ and~$\beta^{k_i}$. Its two absolute squares are central in~$L^1(E)$ and hence scalar, as their spectral projections are central. A nonzero entry would thus be a multiple of a unitary. For distinct degrees this contradicts outerness of~$\beta^{k_i-k_j}$, since inverses of outer automorphisms are outer. For equal degrees the invariant entries are scalars. By orthonormality the invariant projection~$P$ therefore satisfies~$(PA)_{ij}=\delta_{ij}s_i^2 1$.

The closed convex hull of the orbit of~$A$ contains~$PA$. Indeed, its unique vector of smallest norm is invariant and every vector in the hull has projection~$PA$. Taking the inner product with~$A$ and using~\eqref{eq:orbit} yields
\begin{equation}\label{eq:purity}
 1-\Delta^2=\inf_{x\in\U(E)}\norm{F(x)}^2
 \le\langle PA,A\rangle=\sum_i s_i^4\le s_1^2\,.
\end{equation}

It remains to replace the leading tensor by a product of unitaries without losing its squared coefficient in the trace pairing. Extend the polar part of~$b_1$ to~$d\in\U(D)$ and set~$B=\tau_D(|b_1|)>0$. By~\eqref{eq:slice},~$y=s_1c_1/B$ is a contraction in~$E$. Orthogonality in the second tensor factor gives
\begin{equation*}
 \tau\big((d y v^{k_1})^*h\big)
 =s_1\tau_D(d^*b_1)\tau_E(y^*c_1)=s_1^2\,.
\end{equation*}
Every contraction~$y$ in a finite factor is the average of two unitaries. In fact write~$y=f|y|$ with~$f$ unitary and use~$f(|y|\pm i(1-|y|^2)^{1/2})$. One of these unitaries~$e$ gives real trace pairing at least~$s_1^2$ in place of~$y$. Hence~$\norm{h-de v^{k_1}}^2\le2(1-s_1^2)\le2\Delta^2$.

For the second bound, set~$s=s_1^2$. Since~$\sum_i s_i^4\le s^2+(1-s)^2$, inequality~\eqref{eq:purity} gives~$2s(1-s)\le\Delta^2$ and~$s\ge1-\Delta^2$. Hence~$2(1-s)\le\Delta^2/(1-\Delta^2)$ when~$\Delta<1$.
\end{proof}

The constant~$\sqrt2$ in~\eqref{eq:uniform} is optimal over the full range of~$\Delta$. Indeed, in the setting of Proposition~\ref{prop:stage} take unital matrix units~$(e_{ij})$ and~$(f_{ij})$ of size~$q\ge2$ in~$D_n$ and~$E_n$, respectively. Both are~$\II$ factors, so~$q$ can be arbitrarily large. The flip~$h=\sum_{i,j} e_{ij}f_{ji}$ sends a traceless unitary of the second matrix algebra to one in the first by conjugation, giving~$\Delta=1$. Its pairing with~$de v_n^k$ vanishes in nonzero degrees. In degree zero, the orthonormal families~$(\sqrt q\,e_{ij})$ and~$(\sqrt q\,f_{ji})$ give~$|\tau((de)^*h)|\le1/q$ by Cauchy--Schwarz, with equality at~$d=e=1$. Thus the minimum distance is~$\sqrt{2-2/q}$.

\section{Computing the zero set}\label{sec:compute}

Fix~$L\ge3$. We shall determine the phases for which~$\Phi_{L,\lambda}(M_{p,c})$ vanishes. For~$0\le k<p$ put
\begin{equation*}
 \ell_k=\frac{p}{\gcd(k,p)}\,,\qquad
 Z_{p,c}(k)=\{\lambda\in\T:\lambda^{\ell_k}=\eta^{ck^2\ell_k}\}\,.
\end{equation*}
Here~$\ell_k$ is the order of~$k$ in~$\Z/p\Z$. In particular~$\ell_0=1$ and~$Z_{p,c}(0)=\{1\}$. The set~$Z_{p,c}$ in Theorem~\ref{thm:main} is the union of these sets. Indeed,
\begin{equation}\label{eq:roots}
 Z_{p,c}(k)=\{\eta^{k(ck+pb)}:0\le b<\ell_k\}\,,
\end{equation}
since~$\eta^{ck^2}$ is one solution and~$\zeta^k$ has order~$\ell_k$.

\subsection{Realizing the phases}\label{subsec:positive}

Fix~$k,b$ as in~\eqref{eq:roots} and put~$j=ck+pb$. For each~$n\ge1$ let
\begin{equation*}
 U_n=s_{n+1}^{-j}w_n^k\in\U(D_{n+1})\,.
\end{equation*}
On~$D_n$, conjugation by~$U_n$ fixes~$T_n$ and~$r$, rotates the~$g_i$ by~$k$ and sends~$w$ to~$\eta^j w$. In fact the two factors in~$U_n$ contribute~$\zeta^j$ and~$\zeta^{-ck}$ on~$r$, whose product is~$1$. These compatible automorphisms of the~$D_n$ extend to an automorphism~$\theta$ of~$M$ fixing~$R$ pointwise. Indeed their action on the union preserves the trace and extends to a unitary on~$L^2(M)$ implementing~$\theta$. Since~$U_n\in D_{n+1}$,
\begin{equation}\label{eq:witness}
 \Ad U_l(U_n)=\theta(U_n)=\eta^{kj}U_n\qquad(l>n)\,.
\end{equation}

Choose~$\mathbf a$ to start with~$g_0,g_1,g_2$ and fill any remaining entries with~$1$. Given~$\mathbf t$ and~$\varepsilon>0$, take~$u=U_n$ with~$\Ad U_n$ within~$\varepsilon$ of~$\theta$ on each~$t_i$ in~$2$-norm. Such an~$n$ exists because~$\norm{\Ad U_n(x)-\theta(x)}\le2\dist_2(x,D_n)\to0$. After~$z$ is specified, choose~$W=U_l$ with~$l>n$ and the same accuracy on~$\mathbf t,z$. The first term in~\eqref{eq:phi} is at most~$2\varepsilon$, and the second vanishes by~\eqref{eq:witness} at~$\lambda=\eta^{kj}$. For the last term use
\begin{equation*}
 \norm{\theta(z)-z}\le2\norm{z-\El_R z}
 \le3\max_{0\le i\le2}\norm{[z,g_i]}\,.
\end{equation*}
Thus the last term is at most~$\varepsilon$, proving vanishing on~$Z_{p,c}$. Equation~\eqref{eq:lip} gives the upper bound in~\eqref{eq:zeros}.

\subsection{Forcing a single Fourier degree}\label{subsec:negative}

Keeping~$u$ fixed while varying~$z$ will yield a normalizer of some degree~$k$. We can then choose~$z$ to be the second factor in~\eqref{eq:power} and read off the scalar on the first.

\begin{proposition}\label{prop:gap}
For every~$\lambda\in\T$ and~$\varepsilon>2\Phi_{L,\lambda}(M)$, there exists~$0\le k<p$ such that, for every integer~$t\ge1$ satisfying~$p\mid kt$,
\begin{equation}\label{eq:gap}
 |\lambda^t-\eta^{ck^2t}|\le(27t+38)\varepsilon\,.
\end{equation}
\end{proposition}
\begin{proof}
If~$\varepsilon\ge1/32$, the right side of~\eqref{eq:gap} exceeds~$2$, so any~$k$ works. Suppose~$\varepsilon<1/32$. Choose~$\varepsilon'$ strictly between~$2\Phi_{L,\lambda}(M)$ and~$\varepsilon$. Fix~$\mathbf a$ for which the remaining alternating value in~\eqref{eq:phi}, before division by two, is less than~$\varepsilon'$. Choose~$n$ large enough that~$6\dist_2(a_j,D_n)<\varepsilon-\varepsilon'$ for every~$j$. Take~$\mathbf t$ to be the eight unitaries of Proposition~\ref{prop:test}, padded with identities if necessary. There is one~$u\in\U(M)$ such that for each~$z\in\U(E_n)$ a unitary~$W$ satisfies
\begin{equation}\label{eq:plays}
 \begin{aligned}
 \max_i\norm{Wt_iW^*-ut_iu^*}&<\varepsilon\,,\\
 \norm{WuW^*-\lambda u}&<\varepsilon\,,\\
 \norm{WzW^*-z}&<\varepsilon\,.
 \end{aligned}
\end{equation}
The last inequality uses~$\norm{[z,a_j]}\le2\dist_2(a_j,D_n)$ because~$z$ commutes with~$D_n$.

Write~$x=W^*u$ and~$y=\El_{E_n}x$. The first inequality and~\eqref{eq:test} give~$\norm{x-y}\le11\varepsilon/2$. Since~$y$ is a contraction and~$y^*zy\in E_n$,
\begin{equation*}
 \dist_2(u^*zu,E_n)\le\norm{x^*W^*zWx-y^*zy}
 \le\norm{W^*zW-z}+2\norm{x-y}\le12\varepsilon\,.
\end{equation*}
The same~$u$ works for every~$z$, so~$h=u^*$ satisfies~$\Delta\le12\varepsilon<3/8$ in Lemma~\ref{lem:uniform}. Apply~\eqref{eq:small} using Proposition~\ref{prop:stage} and take adjoints. Since~$v_n$ normalizes both factors and~$v_n^p=a_nb_n$, we can reduce the resulting exponent modulo~$p$. Thus for some~$d_0\in\U(D_n)$,~$e_0\in\U(E_n)$ and~$0\le k<p$ we have
\begin{equation}\label{eq:round}
 u_0=d_0e_0v_n^k\,,\qquad \norm{u-u_0}\le\frac{12\varepsilon}{\sqrt{1-(3/8)^2}}<13\varepsilon\,.
\end{equation}

Now fix any admissible~$t$. Write~$u_0^t=d'e'$ as in Lemma~\ref{lem:power}, with~$\Ad u_0(d')=\nu d'$ for~$\nu=\zeta^{ck(kt/p)}=\eta^{ck^2t}$. Use~\eqref{eq:plays} at~$z=e'$ and form~$x,y$ for this choice of~$W$. Since~$y$ commutes with~$d'$,
\begin{align*}
 \norm{Wd'W^*-\nu d'}
 &\le \norm{Wd'W^*-ud'u^*}+2\norm{u-u_0}\\
 &=\norm{[x,d']}+2\norm{u-u_0}
 \le (11+26)\varepsilon\,.
\end{align*}
The last line of~\eqref{eq:plays} controls~$e'$. Estimating the difference of the two products gives
\begin{equation*}
 \norm{Wu_0^t W^*-\nu u_0^t}\le38\varepsilon\,.
\end{equation*}
By~\eqref{eq:plays} and~\eqref{eq:round},~$\norm{Wu_0 W^*-\lambda u_0}\le\varepsilon+2\norm{u-u_0}\le27\varepsilon$. Telescoping the~$t$th powers bounds~$\norm{Wu_0^t W^*-\lambda^t u_0^t}$ by~$27t\varepsilon$. The triangle inequality proves~\eqref{eq:gap}.
\end{proof}

\subsection{Distance to the zero set and the explicit gap}

Take~$t=\ell_k$ in Proposition~\ref{prop:gap}. Choose~$\mu\in Z_{p,c}(k)$ nearest to~$\lambda$, and write~$\lambda=\mu e^{i\theta}$ with~$|\theta|\le\pi/t$. The elementary bound~$\sin x\ge2x/\pi$ on~$[0,\pi/2]$ gives
\begin{equation*}
 \frac{2t}{\pi}\dist(\lambda,Z_{p,c})
 \le\frac{2t}{\pi}|\theta|\le 2|\sin(t\theta/2)|
 =|\lambda^t-\eta^{ck^2t}|\le (27t+38)\varepsilon\,.
\end{equation*}
Here and throughout, distance on~$\T$ is Euclidean distance in~$\C$. Since~$27t+38\le65t$, letting~$\varepsilon$ decrease to~$2\Phi_{L,\lambda}(M)$ gives the lower bound in~\eqref{eq:zeros}. For~$k=0$, taking~$t=1$ rules out the extraneous~$p$th roots of unity allowed by the single test at~$t=p$.

For a numerical separation it is useful to take the same exponent~$t=p$ in every degree. Proposition~\ref{prop:gap} gives
\begin{equation}\label{eq:commongap}
 \Phi_{L,\lambda}(M_{p,c})\ge
 \frac{\min_{0\le k<p}|\lambda^p-\zeta^{ck^2}|}{2(27p+38)}\,.
\end{equation}
For~$p=3$ and~$c=1$, the zero set is~$\{1,\eta,\eta^4,\eta^7\}$. At~$\lambda=\bar\eta$ the numerator in~\eqref{eq:commongap} is the distance from~$\zeta^{-1}$ to~$\{1,\zeta\}$, namely~$\sqrt3$. Combining this estimate with~\eqref{eq:op} gives
\begin{equation}\label{eq:separation}
 \Phi_{L,\eta}(M_{3,1})=0\,,\qquad
 \Phi_{L,\eta}(M_{3,1}^{\op})\ge\frac{\sqrt3}{238}\,.
\end{equation}

\section{Isomorphisms and opposites}\label{sec:classification}

\subsection{Recovering the parameters}

The zero set determines the period and one square class. Indeed, all its elements are~$p^2$th roots of unity and it contains~$\eta^c$, of order~$p^2$. Thus equality of two zero sets forces the periods to agree. For a common period~$p$, if~$\eta^c\in Z_{p,c'}$, then by~\eqref{eq:roots},
\begin{equation*}
 c\equiv k(c'k+pb)\pmod{p^2}
 \qquad\Longrightarrow\qquad c\equiv c'k^2\pmod p\,.
\end{equation*}
Since~$c$ is a unit modulo~$p$, so is~$k$.

Conversely, suppose~$c\equiv c'a^2\pmod p$ for a unit~$a$ modulo~$p$. Choose an integer representative and let~$b$ be its inverse modulo~$m=p^2$. Using tildes for the generators of~$M_{p,c'}$, define a map on the generators of~$M_{p,c}$ by
\begin{equation}\label{eq:iso}
 d_i\mapsto\widetilde d_i^{\,a}\,,\qquad
 s_i\mapsto\widetilde s_i^{\,b}\,,\qquad
 r\mapsto\widetilde r^{\,a}\,,\qquad
 w\mapsto\widetilde w^{\,a}\,,\qquad
 g_0\mapsto\widetilde g_0\,.
\end{equation}
The congruence~$ab\equiv1\pmod m$ preserves the matrix relations and the actions of~$r,w$ on the tensor legs. For the action on~$r$ we have
\begin{equation*}
 \widetilde w^{\,a}\widetilde r^{\,a}\widetilde w^{-a}
 =\zeta^{-c'a^2}\widetilde r^{\,a}=\zeta^{-c}\widetilde r^{\,a}\,.
\end{equation*}
On~$\Gamma=\Z*(\Z/m\Z)$ the assignment in~\eqref{eq:iso} is an isomorphism sending~$g_j$ to~$\widetilde g_{aj}$, so it carries the free subgroup onto its counterpart. This preserves the trivial action on~$R$. Hence~\eqref{eq:iso} defines a homomorphism on finite Fourier sums over the finite tensor legs. It preserves the trace there, since only the identity group coefficient and degree zero in~$r$ contribute on either side. The images generate the target, so the induced~$L^2$ isometry is onto and implements a normal isomorphism.

There is also a complex-linear~$*$-anti-isomorphism from~$M_{p,c}$ to~$M_{p,-c}$. Transpose each matrix leg, so~$d_i$ is fixed and~$s_i$ is sent to~$s_i^{-1}$, and send~$r,w,g_0$ to the corresponding generators, reversing the order of products. Transposition changes the action of~$d_i$ to that of~$d_i^{-1}$, exactly as reversal of conjugation by~$w$ requires, and likewise for~$r$. The relation on~$r$ becomes~$\widetilde w^{-1}\widetilde r\widetilde w=\zeta^{-c}\widetilde r$ in the target. Reversing words in the free product gives a group anti-isomorphism sending~$g_j=w^jg_0w^{-j}$ to~$\widetilde g_{-j}$. The same Fourier coefficient check preserves the trace, so this map extends to the von Neumann algebras, equivalently to an isomorphism~$M_{p,c}^{\op}\cong M_{p,-c}$.

An isomorphism preserves all sentence values, and elementary equivalence in particular preserves the zero set computed in Section~\ref{sec:compute}. This proves the classification in Theorem~\ref{thm:main}. Taking~$c'=-c$ gives the criterion for the opposite. For odd prime~$p$, cyclicity of~$(\Z/p\Z)^\times$ gives the criterion~$p\equiv1\pmod4$ for the existence of a square root of~$-1$.

\subsection{Ultrapowers and embeddings}

By \L{}o\'s's theorem,~\eqref{eq:phi} has the same value in every tracial ultrapower of a given factor. Indeed, if a unitary is represented by a bounded family~$(x_i)$, the polar decomposition estimate of Section~\ref{sec:sentence} gives unitaries~$v_i$ with~$\norm{x_i-v_i}\le\norm{1-x_i^*x_i}\to0$ along the ultrafilter. Trace expressions and continuous connectives commute with ultralimits. So do infima and suprema, by choosing coordinatewise optimizers up to an arbitrary fixed tolerance and then letting it tend to zero.

To see that ultrapowers of factors are factors, recall that the closed convex hull in~$L^2$ of the unitary conjugates of~$x$ contains~$\tau(x)1$, giving
\begin{equation*}
 \norm{x-\tau(x)1}\le\sup_{u\in\U(M)}\norm{[x,u]}\,.
\end{equation*}
Indeed, the unique vector of least norm in that hull is central and has the trace of~$x$. The inequality passes to the ultrapower, and an isomorphism of finite factors preserves their normalized traces. Thus different zero sets preclude isomorphic ultrapowers even for different ultrafilters.

To see the McDuff property, conjugate consecutive pairs of legs of~$T$ by~$e_i\otimes e_j\mapsto e_{i+j}\otimes e_j$. This sends~$d\otimes d$ to~$d\otimes1$, giving~$(T,\rho)\cong(T\bt T,\rho\otimes\id)$ after regrouping. Both actions in the construction are trivial on the second copy of~$T$, so~$M_{p,c}\cong M_{p,c}\bt T$. Together with~\eqref{eq:separation}, this proves Theorem~\ref{thm:peterson}.

We finish by showing why universal sentences alone cannot detect the distinction. Put~$A=T\bt L(\F_m)$. The inclusions of the coefficient algebras and the finite regular representations give unital trace-preserving embeddings
\begin{equation*}
 A\ \subset\ M_{p,c}\ \lhook\joinrel\longrightarrow\
 M_m(\C)\bt R\bt L(\F_m)\ \lhook\joinrel\longrightarrow\
 M_{mp}(\C)\bt A\ \cong\ A\,.
\end{equation*}
For a trace-preserving action~$\alpha$ of a finite group on~$B$, the regular representation places~$b\in B$ on the diagonal with entries~$\alpha_{g^{-1}}(b)$ and represents group elements by left translations. The product trace extracts the trace of the identity coefficient. For the last isomorphism, split each~$M_{p^2}(\C)$ into two copies of~$M_p(\C)$ and take out the first three copies to obtain~$M_{p^3}(\C)$.

The same embeddings compare different periods. Write~$T^{(p)}$ and~$A^{(p)}$ for the algebras~$T,A$ at period~$p$. Inside~$T^{(q)}$ choose a unital copy of~$M_{p^2}(\C)$, then choose another in its relative commutant, and continue in the commutant of the finite tensor product already chosen. At each step this commutant is a~$\II$ factor, being isomorphic to a corner cut out by a minimal matrix projection. A partition of unity into~$p^2$ equivalent projections gives the required matrix units. The product traces thus give an embedding~$T^{(p)}\hookrightarrow T^{(q)}$. Also, if~$x,y$ are two free generators of~$\F_{q^2}$, the elements~$x^i y x^{-i}$ for~$0\le i<p^2$ freely generate a copy of~$\F_{p^2}$, as is seen by reducing words in successive nonzero powers of distinct conjugates. Tensoring the embeddings gives~$A^{(p)}\hookrightarrow A^{(q)}$. Thus any two factors in the family embed into each other.

A supremum of a quantifier-free expression over a subalgebra is bounded by the same supremum over the ambient algebra, with the reverse inequality for infima. The two embeddings therefore give equality of both universal and existential theories, including for the pair in~\eqref{eq:separation}.

\end{document}